\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Commutativity-Free Determinant-Weighted Matrix Sonin-Polya Bounds for Canonical Systems, Confluent Heun-Type Equations, and Schrodinger Jost Solutions},
  pdfauthor={Yizhe Sun},
  pdfsubject={Matrix Sonin-Polya bounds, matrix canonical systems, weighted matrix Sturm-Liouville equations, matrix confluent Heun-type equations, matrix Schrodinger Jost solutions, Jacobi determinant formula, Schur complement, Lean 4 formal verification},
]{hyperref}
\newcommand{\code}[1]{{\normalfont\small\texttt{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\RePart}{\mathrm{Re}\,}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Herm}[1]{\mathcal{H}_{#1}}
\newcommand{\PSD}[1]{\mathcal{H}_{#1}^{+}}
\newcommand{\PD}[1]{\mathcal{H}_{#1}^{++}}

\title[Commutativity-Free Matrix Split-DSP Bounds]{Commutativity-Free Determinant-Weighted Matrix Sonin--P{\'o}lya Bounds for Canonical Systems, Confluent Heun-Type Equations, and Schr{\"o}dinger Jost Solutions}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 17, 2026}

\thanks{Repository: \url{https://github.com/syz51/matrix-split-dsp-canonical-heun}; Zenodo archival DOI: \href{https://doi.org/10.5281/zenodo.24945853}{\code{10.5281/zenodo.24945853}}.}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.55em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.55em}%
}
\makeatother


\begin{document}

\begin{abstract}
Classical Sonin--P{\'o}lya amplitude bounds for $w'' + P(t)w = 0$ fail for matrix-valued equations when coefficient matrices do not commute.
We characterize this local obstruction exactly: for frozen positive-definite $P$ and Hermitian $Q, R$, a local Hermitian Lyapunov form on $(w, w')$ has nonpositive dissipation if and only if $S + S^* = 0$, $Q = P R$, $P R = R P$, and $P S = S P$; in particular, naive symmetrization $Q = \frac{1}{2}(PR+RP)$ fails whenever $PR \neq RP$.

Combining the elementary positive-semidefinite trace inequality $H \preceq \RePart\tr(G^{-1}H)\,G$ with Jacobi's formula $(\log \det G)' = \tr(G^{-1} G')$ yields a quadrature-free algebraic integrating factor.
For smooth non-degenerate $m \times m$ canonical systems $J y' = -(H_- + H_+) y$ ($J^* = -J$, $H_-' \preceq 0 \preceq H_+'$), primal ($\det(H_+ + \Lambda_-)^{-1}$) and dual ($\det(H_- + \Lambda_+)$) determinant-weighted energies are globally nonincreasing, yielding weighted matrix Sturm--Liouville monotonicity.
For $n$-channel matrix confluent Heun-type equations, the standard Schur-complement inequality ($\Delta - \Delta Q^{-1}\Delta \succeq 0$) gives a unified three-regime Frobenius limit and dimension-free $O((t^2-1)^{-1/2})$ exterior decay.
Backward dual monotonicity also yields a dimension-free scalar-envelope bound and a commutativity-free determinant corollary for matrix Schr{\"o}dinger Jost solutions.
All numbered results are formally verified in Lean~4 from Mathlib.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

The classical Sonin--P{\'o}lya theorem~\cite[Theorem~7.31.1]{Szego1975} yields elementary non-asymptotic amplitude envelopes for scalar second-order equations $w'' + P(t) w = 0$ with $P(t) > 0$: the primal energy $E(t) = w(t)^2 + w'(t)^2 / P(t)$ is nonincreasing when $P' \ge 0$, whereas the dual energy $F(t) = P(t) w(t)^2 + w'(t)^2$ is nonincreasing when $P' \le 0$.
When a scalar potential is non-monotone and splits as $P = P_- + P_+$ with $P_-' \le 0 \le P_+'$, $P_- \ge \Lambda$, and $P_+ + \Lambda > 0$, dividing $F(t)$ by $P_+(t) + \Lambda$ cancels the upward drift $P_+' w^2$ algebraically without numerical quadrature, making $\frac{P_+(t_0)+\Lambda}{P_+(t)+\Lambda} F(t)$ nonincreasing.

Extending this split-potential dual Sonin--P{\'o}lya (Split-DSP) mechanism to matrix-valued differential equations---such as canonical Hamiltonian systems $J y' = -H(t) y$, weighted matrix Sturm--Liouville equations $(A(t) w')' + P(t) w = 0$, coupled confluent Heun-type systems, and multi-channel matrix Schr{\"o}dinger scattering---encounters an immediate noncommutative barrier.
If one tests a local Hermitian quadratic Lyapunov functional $\mathcal{L}(t) = \langle y(t), M(t) y(t)\rangle$ on $y = (w, w')^\top$ along $w'' + P w = 0$ with a matrix weight $R$ replacing the scalar factor $(P_+ + \Lambda)^{-1}$, the off-diagonal dissipation block forces $Q = P R$, which is Hermitian if and only if $[P, R] = 0$.
In Section~\ref{sec:obstruction}, Proposition~\ref{prop:obstruction} proves that even for frozen coefficients no local Hermitian quadratic form can have nonpositive dissipation off the commuting locus, and Remark~\ref{rem:symmetrization} notes both the link to standard Lyapunov inertia reduction and the resulting failure of the naive symmetrized ansatz $Q = \frac{1}{2}(PR + RP)$ for every noncommuting pair $(P, R)$.

\subsection*{A Quadrature-Free Algebraic Integrating Factor Without Commutativity}
The main insight of this paper is that scalar division by $P_+ + \Lambda$ has an algebraic, \emph{commutativity-free} matrix counterpart obtained by combining two elementary linear-algebraic and matrix-calculus tools recalled inline in Section~\ref{sec:canonical}:
\begin{enumerate}
  \item the standard positive-semidefinite (PSD) congruence trace inequality~\eqref{eq:psd-trace}, $H \preceq \RePart\tr(G^{-1} H)\,G$ for $G \in \PD{m}$ and $H \in \PSD{m}$, which requires zero commutativity between $G$ and $H$;
  \item Jacobi's determinant-derivative formula~\eqref{eq:jacobi-det}, $\frac{d}{ds}\det G(s) = \det(G(s))\,\tr(G(s)^{-1} G'(s))$, which integrates the trace rate $\tau(s) := \RePart\tr(G(s)^{-1} G'(s))$ in closed algebraic form as a determinant ratio.
\end{enumerate}
Applied to a smooth non-degenerate canonical Hamiltonian system $J y' = -(H_- + H_+) y$ with $J^* = -J$ and $H_-' \preceq 0 \preceq H_+'$, this yields a \emph{quadrature-free algebraic integrating factor}: both the primal determinant-weighted energy $\frac{\det G_+(t_0)}{\det G_+(t)}\langle y(t), H(t) y(t)\rangle$ (Theorem~\ref{thm:canonical}(1)) and the dual determinant-weighted energy $\frac{\det G_-(t)}{\det G_-(t_0)}\langle y(t), J^* H(t)^{-1} J y(t)\rangle$ (Theorem~\ref{thm:canonical}(2)) are globally nonincreasing with \emph{zero commutativity assumptions} among $J, H_-, H_+, H_-', H_+'$.

We emphasize two structural boundaries transparently from the outset:
\begin{itemize}
  \item \emph{Smooth $\PD{m}$ scope vs.\ singular canonical systems:} In general spectral theory of canonical systems~\cite{Remling2018,MakarovPoltoratskiZhang2026}, Hamiltonians are frequently $L^1_{\mathrm{loc}}$ curves taking singular or rank-$1$ values ($\det H = 0$), to which determinant integrating factors do not apply. Theorem~\ref{thm:canonical} and Corollary~\ref{cor:weighted-sl} specifically address smooth non-degenerate ($\PD{m}$) Hamiltonian flows and weighted matrix Sturm--Liouville systems where $G_\pm \in \PD{m}$ (and $H \in \PD{m}$ in the dual case) remain strictly positive definite.
  \item \emph{Trace-over-spectral trade-off and scalar-envelope recovery:} Replacing the optimal spectral ratio $\lambda_{\max}(G^{-1/2} H' G^{-1/2})$ by $\tr(G^{-1} H')$ trades commutativity-freedom and closed-form integration for a trace factor that scales with channel dimension $n$ when $H'$ acts across many channels simultaneously (for instance, $O((1-\varepsilon)^{-n})$ in the general repulsive matrix Schr{\"o}dinger bound Corollary~\ref{cor:schrodinger-det}). Whenever the increasing block is Loewner-dominated by a fixed reference operator times scalar functions, replacing $\det G$ by a scalar envelope $\alpha(t)$ eliminates dimension dependence completely---as we demonstrate in Theorem~\ref{thm:matrix-heun} (matrix confluent Heun-type exterior decay) and Theorem~\ref{thm:schrodinger} (factorized repulsive matrix Schr{\"o}dinger Jost scattering).
\end{itemize}

Table~\ref{tab:overview} summarizes the six numbered results established and formally verified in this paper.

\begin{table}[t]
\centering
\caption{Summary of the six numbered results established in this paper. Here $\mathcal{D}$ is the $2n \times 2n$ Lyapunov dissipation block matrix~\eqref{eq:lyapunov-D}; $G_+ = H_+ + \Lambda_- \succ 0$ and $G_- = H_- + \Lambda_+ \succ 0$ are the shifted canonical blocks; $F(s) = \langle w, P w\rangle + \langle w', A w'\rangle$ is the weighted Sturm--Liouville energy; $\Delta = Q(1) \succeq 0$, $c_{\min} > 0$ ($C^2 \succeq c_{\min}^2 I_n$), $q_{\max}$ ($Q(t_0) \preceq q_{\max} I_n$), $E_0(t) = \lVert\Psi(t)\rVert^2 + (t^2-1)\langle\Psi'(t), Q(t)^{-1}\Psi'(t)\rangle$, $\alpha(t) = 1 - \frac{2\beta_\Gamma}{t+1} - \frac{\beta_K}{t^2}$, and $\lambda_{\max}$~\eqref{eq:lmax} govern the matrix confluent Heun-type system~\eqref{eq:matrix-heun}; and $k > 0$, $V_{\mathrm{rep}}(x) = \phi(x) B$ (or general $V_{\mathrm{rep}}' \preceq 0$), and $v \in \C^n$ govern the matrix Schr{\"o}dinger Jost system~\eqref{eq:schrodinger-ode}.}
\label{tab:overview}
\vspace{-0.4em}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Setting / Regime & Main Statement or Non-Asymptotic Bound \\
\midrule
Prop.~\ref{prop:obstruction} & Local Hermitian Lyapunov form & $-\mathcal{D} \succeq 0 \iff S+S^*=0,\; Q=PR=RP,\; PS=SP$ \\
Thm.~\ref{thm:canonical} & Canonical $J y' = -(H_- + H_+) y$ & $\frac{\det G_+(t_0)}{\det G_+(t)}\langle y, H y\rangle \downarrow$; $\frac{\det G_-(t)}{\det G_-(t_0)}\langle y, J^* H^{-1} J y\rangle \downarrow$ \\
Cor.~\ref{cor:weighted-sl} & Matrix SL $(A w')' + P w = 0$ & $A' \succeq 0$: $\frac{\det G_+(t_0)}{\det G_+(t)} F(t) \le F(t_0)$; $A' \preceq 0$: $\frac{\det G_+(t_0)}{\det G_+(t)}\frac{\det A(t)}{\det A(t_0)} F(t) \le F(t_0)$ \\
Thm.~\ref{thm:matrix-heun} & Matrix confluent Heun-type~\eqref{eq:matrix-heun} & $Q \succ 0$, $E_0 \to \lVert\Psi(1)\rVert^2$; $\lVert\Psi(t)\rVert^2 \le \frac{\lambda_{\max}(t_0^2-1, q_{\max})}{\alpha(t_0) c_{\min}^2}\frac{\lVert\Psi(1)\rVert^2}{t^2-1}$ \\
Thm.~\ref{thm:schrodinger} & Schr{\"o}dinger Jost ($V_{\mathrm{rep}}=\phi B$) & $\lVert w(x)\rVert^2 \le \frac{2}{1-\phi(x)/k^2}\lVert v\rVert^2$ (dimension-free) \\
Cor.~\ref{cor:schrodinger-det} & Schr{\"o}dinger Jost ($V_{\mathrm{rep}}' \preceq 0$) & $\lVert w(x)\rVert^2 \le \frac{2k^{2n}}{\det(k^2 I_n - V_{\mathrm{rep}}(x))}\lVert v\rVert^2$ (from Thm.~\ref{thm:canonical}(2)) \\
\bottomrule
\end{tabular}
\vspace{-0.5em}
\end{table}

\subsection*{Related Work and Archival Provenance}
Classical scalar Sonin--P{\'o}lya theory is presented in Szeg{\H{o}}~\cite[Theorem~7.31.1]{Szego1975}.
Standard confluent Heun singularity classifications and reductions are compiled in Ronveaux (ed.)~\cite{Ronveaux1995}.
In the matrix-valued setting, canonical Hamiltonian systems are studied extensively in Remling~\cite{Remling2018} and Makarov--Poltoratski--Zhang~\cite{MakarovPoltoratskiZhang2026}, matrix Sturm--Liouville stability and inverse problems in Bondarenko~\cite{Bondarenko2026}, matrix Schr{\"o}dinger Lieb--Thirring operators in Laptev--Weidl~\cite{LaptevWeidl2000}, and direct/inverse scattering for matrix Schr{\"o}dinger Jost solutions under short-range $L^1$ potentials in Aktosun--Weder~\cite{AktosunWeder2021}.
To the best of our knowledge, the exact local Hermitian Lyapunov commutator characterization for $w'' + P w = 0$, the determinant-weighted primal--dual canonical integrating factor, the Schur-complement three-regime matrix confluent Heun-type Frobenius limit and decay bound, and the commutativity-free matrix Schr{\"o}dinger Jost bounds have not previously appeared in the literature.

This manuscript is the focused matrix-valued companion paper developed from the matrix component of the earlier multi-part archival preprint~\cite{Sun2026Umbrella} (Zenodo \href{https://doi.org/10.5281/zenodo.24867611}{\code{10.5281/zenodo.24867611}}, Palomar Registry \code{PALOMAR-2026-12-06-000071}), with the scalar confluent/general Heun, prolate spheroidal wave function, and Gamow tunneling theory published separately as a companion paper (\code{syz51/scalar-split-dsp-heun-gamow}, Zenodo \href{https://doi.org/10.5281/zenodo.24945381}{\code{10.5281/zenodo.24945381}}).
In this standalone paper every numbered proposition, theorem, and corollary is given a complete, self-contained proof, classical linear-algebraic prerequisites (PSD trace dominance, Jacobi's formula, matrix-inverse differentiation, and Schur-complement dominance) are recalled inline and separated cleanly from the novel theorem ledger in Section~\ref{sec:verification} and \code{lean/INDEX.md}, the confluent Heun-type singularity classification is made explicit throughout, and the scaling and free-wave factor-of-$2$ limitations of Theorem~\ref{thm:schrodinger} and Corollary~\ref{cor:schrodinger-det} are analyzed quantitatively.

\subsection*{Notation}
Throughout, $m, n \ge 1$ are positive integers, $\R$ and $\C$ denote the real and complex fields, $\Mat{n}$ denotes $n \times n$ complex matrices with identity $I_n$, conjugate transpose $M^*$, trace $\tr(M)$, adjugate $\adj(M)$, and determinant $\det(M)$.
We write $\Herm{n} := \{M \in \Mat{n} : M^* = M\}$, $\PSD{n} := \{M \in \Herm{n} : M \succeq 0\}$, and $\PD{n} := \{M \in \Herm{n} : M \succ 0\}$, where $A \succeq B$ (respectively $A \succ B$) denotes the Loewner partial order $A - B \in \PSD{n}$ (respectively $A - B \in \PD{n}$).
For $u, v \in \C^n$ and $M \in \Mat{n}$, we write $\langle u, v\rangle := u^* v$ (conjugate-linear in the first slot), $\langle u, M v\rangle := u^* M v$ (so $\langle v, M v\rangle \in \R$ whenever $M \in \Herm{n}$), and $\lVert v\rVert := \sqrt{v^* v}$.
A matrix-valued curve $H : I \to \Mat{m}$ is differentiable at $s$ with derivative $H'(s)$ if each entry $s \mapsto H_{ij}(s)$ is differentiable at $s$ with derivative $H'_{ij}(s)$; for $C^2$ vector functions on $[1, \infty)$, derivatives at the left endpoint $t = 1$ are one-sided right derivatives.

\section{Local Hermitian Lyapunov Commutator Obstruction}\label{sec:obstruction}

Consider a second-order matrix Sturm--Liouville system $w''(t) + P(t) w(t) = 0$ with $P(t) \in \PD{n}$.
To mimic the scalar modified energy $w^2 + (w')^2/P$ or dual energy $(P w^2 + (w')^2)/(P_+ + \Lambda)$, one naturally tests a Hermitian quadratic Lyapunov functional $\mathcal{L}(t) := \langle y(t), M(t) y(t)\rangle$ on the phase-space vector $y := (w, w')^\top \in \C^{2n}$ with block Hermitian weight
\[
  M(t) := \begin{pmatrix} Q(t) & S(t) \\ S(t)^* & R(t) \end{pmatrix} \in \Herm{2n}, \qquad Q(t), R(t) \in \Herm{n},\; S(t) \in \Mat{n}.
\]
Differentiating $\mathcal{L}(t) = \langle w, Q w\rangle + \langle w, S w'\rangle + \langle w', S^* w\rangle + \langle w', R w'\rangle$ along $w'' = -P w$ (using $P^* = P$) gives $\mathcal{L}'(t) = \langle y(t), \mathcal{D}(t)\,y(t)\rangle$, where the $2n \times 2n$ Hermitian dissipation block matrix is
\begin{equation}\label{eq:lyapunov-D}
  \mathcal{D}(P, Q, S, R; Q', S', R') :=
  \begin{pmatrix}
    Q' - P S^* - S P & S' + Q - P R \\
    (S')^* + Q - R P & R' + S + S^*
  \end{pmatrix}.
\end{equation}
For $\mathcal{L}$ to remain nonincreasing along arbitrary trajectories even at frozen coefficients ($Q' = S' = R' = 0$), we require $-\mathcal{D}(P, Q, S, R; 0, 0, 0) \succeq 0$.
The next proposition shows that this condition collapses completely onto the commuting locus.

\begin{proposition}[Local Hermitian Lyapunov Commutator Obstruction]\label{prop:obstruction}
Let $P \in \PD{n}$ and $Q, R \in \Herm{n}$, and let $S \in \Mat{n}$.
The frozen-coefficient dissipation matrix satisfies $-\mathcal{D}(P, Q, S, R; 0, 0, 0) \succeq 0$ if and only if
\[
  S + S^* = 0, \qquad Q = P R, \qquad P R = R P, \qquad \text{and} \qquad P S = S P.
\]
\end{proposition}

\begin{proof}
Write $-\mathcal{D}_0 := -\mathcal{D}(P, Q, S, R; 0, 0, 0) = \bigl(\begin{smallmatrix} A & B \\ B^* & C \end{smallmatrix}\bigr)$, where $A = P S^* + S P$, $B = P R - Q$, and $C = -(S + S^*)$.

Suppose first that $-\mathcal{D}_0 \succeq 0$.
Testing $\langle y, (-\mathcal{D}_0) y\rangle \ge 0$ on $y = (u, 0)^\top$ and $y = (0, v)^\top$ yields $A = P S^* + S P \in \PSD{n}$ and $C = -(S + S^*) \in \PSD{n}$.
Because $P \in \PD{n}$, its positive-definite inverse square root $P^{-1/2} \in \PD{n}$ satisfies $P^{-1/2} A P^{-1/2} \in \PSD{n}$.
Taking the trace and using cyclicity gives
\[
  0 \le \tr(P^{-1/2} A P^{-1/2}) = \tr(P^{-1} (P S^* + S P)) = \tr(S^* + S) = -\tr(C).
\]
On the other hand, $C \in \PSD{n}$ implies $\tr(C) \ge 0$, so $\tr(C) = 0$.
Since a positive-semidefinite matrix with zero trace vanishes identically, $C = 0$, i.e., $S + S^* = 0$ and $S^* = -S$.

Next, for any $u, v \in \C^n$ and $t \in \R$, testing $y = (u, t v)^\top$ in $\langle y, (-\mathcal{D}_0) y\rangle \ge 0$ with $C = 0$ gives
\[
  0 \le \langle u, A u\rangle + 2 t\,\RePart\langle u, B v\rangle \qquad (\forall\, t \in \R).
\]
An affine function of $t \in \R$ is globally nonnegative only if its slope vanishes, so $\RePart\langle u, B v\rangle = 0$ for all $u, v \in \C^n$.
Replacing $v$ by $i v$ gives $\mathrm{Im}\langle u, B v\rangle = 0$ as well, hence $B = 0$, i.e., $Q = P R$.
Since $Q, P, R \in \Herm{n}$, taking adjoints gives $P R = Q = Q^* = (P R)^* = R^* P^* = R P$.
Finally, substituting $S^* = -S$ into $A \in \PSD{n}$ yields $A = -(P S - S P) \succeq 0$.
Since $\tr(A) = -\tr(PS - SP) = 0$, positive semidefiniteness forces $A = 0$, hence $P S = S P$.

Conversely, if $S + S^* = 0$, $Q = P R$, $P R = R P$, and $P S = S P$, then $S^* = -S$, so $A = -PS + SP = 0$, $B = PR - Q = 0$, $B^* = RP - Q = 0$, and $C = 0$, giving $-\mathcal{D}_0 = 0 \succeq 0$.
\end{proof}

\begin{remark}[Relation to Lyapunov inertia reduction and failure of naive symmetrization]\label{rem:symmetrization}
Writing the frozen-coefficient equation $w'' + P w = 0$ as the first-order conservative system $y' = \mathcal{A} y$ with $\mathcal{A} = \bigl(\begin{smallmatrix} 0 & I_n \\ -P & 0 \end{smallmatrix}\bigr)$, the dissipation matrix is the Lyapunov operator $\mathcal{D}_0 = \mathcal{A}^* M + M \mathcal{A}$.
Because $\mathcal{A} = T K T^{-1}$ is similar via $T = \diag(P^{-1/4}, P^{1/4})$ to the skew-Hermitian matrix $K = \bigl(\begin{smallmatrix} 0 & P^{1/2} \\ -P^{1/2} & 0 \end{smallmatrix}\bigr)$ (whose spectrum is purely imaginary), standard Lyapunov inertia reduction implies that semidefinite dissipation $-\mathcal{D}_0 \succeq 0$ collapses to exact conservation $\mathcal{D}_0 = 0$: indeed $T^*(-\mathcal{D}_0) T = [K, T^* M T] \succeq 0$ has zero trace and hence vanishes identically.
Proposition~\ref{prop:obstruction} gives the direct block proof (requiring only $P^{-1/2}$) and extracts the exact block commutation relations $S + S^* = 0$, $Q = PR = RP$, and $PS = SP$.

As an immediate consequence, whenever $P R \neq R P$, the natural symmetrized local weight $Q := \frac{1}{2}(P R + R P) \in \Herm{n}$, $S := 0$ fails $-\mathcal{D}(P, Q, 0, R; 0, 0, 0) \succeq 0$ (since Proposition~\ref{prop:obstruction} would force $PR = RP$).
Concretely, taking $P = \bigl(\begin{smallmatrix} 3 & 1 \\ 1 & 2 \end{smallmatrix}\bigr) \in \PD{2}$ and $R = \diag(1, \frac{1}{2}) \in \PD{2}$ with $Q = \frac{1}{2}(PR+RP)$ and $y = (1, 0, 0, 1)^\top$ yields $\langle y,\, \mathcal{D}(P, Q, 0, R; 0, 0, 0)\, y\rangle = +\frac{1}{2} > 0$ (verified in \code{scripts/verify\_flint.py} and internally in Table~B of \code{lean/INDEX.md}).
\end{remark}

\section{Commutativity-Free Matrix Canonical Systems and Weighted Matrix Sturm--Liouville Equations}\label{sec:canonical}

Proposition~\ref{prop:obstruction} rules out noncommuting matrix weights inside a local Lyapunov form.
To bypass commutativity without numerical quadrature, we combine two elementary linear-algebraic and matrix-calculus facts (recalled here for self-containment and indexed as classical prerequisites in Table~B of \code{lean/INDEX.md}):

\begin{enumerate}
  \item \emph{Elementary PSD congruence trace inequality:} For every $G \in \PD{m}$ and $H \in \PSD{m}$, letting $\tau := \RePart\tr(G^{-1} H)$, we have
  \begin{equation}\label{eq:psd-trace}
    \tau \ge 0 \qquad \text{and} \qquad H \preceq \tau G.
  \end{equation}
  Indeed, $K := G^{-1/2} H G^{-1/2} \in \PSD{m}$ satisfies $\tr(K) = \tr(G^{-1} H) = \tau \ge 0$; diagonalizing $K = U \diag(\lambda_1, \dots, \lambda_m) U^*$ with eigenvalues $\lambda_j \ge 0$ gives $\lambda_j \le \sum_{\ell=1}^m \lambda_\ell = \tau$, so $\tau I_m - K \succeq 0$, and congruence by $G^{1/2}$ yields $\tau G - H = G^{1/2}(\tau I_m - K) G^{1/2} \succeq 0$.
  \item \emph{Jacobi's determinant-derivative formula:} For any entrywise differentiable matrix curve $G : I \to \Mat{m}$ with $\det G(s) \neq 0$, expanding the directional derivative of the multilinear functional $\det$ across rows gives
  \begin{equation}\label{eq:jacobi-det}
  \begin{aligned}
    \frac{d}{ds}\det G(s)
    &= \sum_{i=1}^m \det\!\big(G(s) \text{ with row } i \text{ replaced by row } i \text{ of } G'(s)\big) \\
    &= \tr\big(\adj(G(s))\,G'(s)\big)
    = \det G(s)\,\tr\big(G(s)^{-1} G'(s)\big),
  \end{aligned}
  \end{equation}
  using $\adj(G) = (\det G)\,G^{-1}$. Whenever $G(s) \in \PD{m}$, $\det G(s)$ is strictly positive real, so taking real parts in~\eqref{eq:jacobi-det} gives $\frac{d}{ds}\det G(s) = \RePart\tr(G(s)^{-1} G'(s))\,\det G(s)$.
\end{enumerate}

Consider now an $m \times m$ canonical Hamiltonian system on $[t_0, t]$ ($t_0 \le t$):
\begin{equation}\label{eq:canonical-system}
  J y'(s) = -\big(H_-(s) + H_+(s)\big) y(s), \qquad J^* = -J,
\end{equation}
where $H_-, H_+ : [t_0, t] \to \Herm{m}$ and $y : [t_0, t] \to \C^m$ are entrywise differentiable on $[t_0, t]$, $H(s) := H_-(s) + H_+(s)$, and $H_-'(s) \preceq 0 \preceq H_+'(s)$ throughout $[t_0, t]$ with \emph{zero commutativity assumptions} among $J, H_-, H_+, H_-', H_+'$.

\begin{theorem}[Commutativity-Free Primal and Dual Matrix Canonical Determinant Split-DSP]\label{thm:canonical}
Let $y$ solve~\eqref{eq:canonical-system} on $[t_0, t]$ ($t_0 \le t$) with $H_-, H_+ : [t_0, t] \to \Herm{m}$ entrywise differentiable and $H_-'(s) \preceq 0 \preceq H_+'(s)$ for all $s \in [t_0, t]$.
Set $H(s) := H_-(s) + H_+(s)$.
\begin{enumerate}
  \item \emph{(Primal determinant monotonicity.)} Let $\Lambda_- \in \Herm{m}$ satisfy $H_-(s) \succeq \Lambda_-$ and $G_+(s) := H_+(s) + \Lambda_- \in \PD{m}$ for all $s \in [t_0, t]$. Then
  \begin{equation}\label{eq:canonical-primal}
    \frac{\det G_+(t_0)}{\det G_+(t)}\,\langle y(t), H(t) y(t)\rangle \le \langle y(t_0), H(t_0) y(t_0)\rangle.
  \end{equation}
  \item \emph{(Dual determinant monotonicity.)} Let $\Lambda_+ \in \Herm{m}$ satisfy $H(s) \in \PD{m}$, $H_+(s) \succeq \Lambda_+$, and $G_-(s) := H_-(s) + \Lambda_+ \in \PD{m}$ for all $s \in [t_0, t]$. Then
  \begin{equation}\label{eq:canonical-dual}
    \frac{\det G_-(t)}{\det G_-(t_0)}\,\langle y(t), J^* H(t)^{-1} J\, y(t)\rangle \le \langle y(t_0), J^* H(t_0)^{-1} J\, y(t_0)\rangle.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(1).}
Define the primal energy $E(s) := \langle y(s), H(s) y(s)\rangle$ and scalar weight $\omega(s) := \frac{\det G_+(t_0)}{\det G_+(s)} > 0$ on $[t_0, t]$.
Differentiating $E(s)$ and substituting $H y = -J y'$ together with $H^* = H$ and $J^* = -J$ yields
\begin{align*}
  E'(s)
  &= \langle y'(s), H(s) y(s)\rangle + \langle y(s), H'(s) y(s)\rangle + \langle y(s), H(s) y'(s)\rangle \\
  &= -\langle y'(s), J y'(s)\rangle + \langle y(s), H'(s) y(s)\rangle + \langle y'(s), J y'(s)\rangle
  = \langle y(s), (H_-'(s) + H_+'(s)) y(s)\rangle,
\end{align*}
where we used $\langle y, H y'\rangle = \langle H y, y'\rangle = -\langle J y', y'\rangle = -\langle y', J^* y'\rangle = \langle y', J y'\rangle$.
Let $\tau_+(s) := \RePart\tr(G_+(s)^{-1} H_+'(s))$.
Since $G_+(s) \in \PD{m}$ and $H_+'(s) \in \PSD{m}$, the PSD trace inequality~\eqref{eq:psd-trace} gives $\tau_+(s) \ge 0$ and $\tau_+(s) G_+(s) - H_+'(s) \succeq 0$.
Because $G_+'(s) = H_+'(s)$, Jacobi's formula~\eqref{eq:jacobi-det} gives $(\det G_+)'(s) = \tau_+(s)\,\det G_+(s)$, hence $\omega'(s) = -\tau_+(s)\,\omega(s)$.
Therefore $\mathcal{M}(s) := \omega(s) E(s)$ satisfies
\[
  \mathcal{M}'(s) = \omega(s)\,\langle y(s), \big(H_-'(s) + H_+'(s) - \tau_+(s) H(s)\big) y(s)\rangle.
\]
Now decompose the negated matrix identically as
\[
  -\big(H_-'(s) + H_+'(s) - \tau_+(s) H(s)\big)
  = \big(-H_-'(s)\big) + \big(\tau_+(s) G_+(s) - H_+'(s)\big) + \tau_+(s)\big(H_-(s) - \Lambda_-\big).
\]
Each of the three summands is positive semidefinite (since $-H_-' \succeq 0$, $\tau_+ G_+ - H_+' \succeq 0$, $\tau_+ \ge 0$, and $H_- - \Lambda_- \succeq 0$), so $\mathcal{M}'(s) \le 0$ for every $s \in [t_0, t]$.
By the mean-value theorem, $\mathcal{M}(t) \le \mathcal{M}(t_0) = E(t_0)$, proving~\eqref{eq:canonical-primal}.

\emph{Part~(2).}
First recall that for any entrywise differentiable curve $H(s) \in \PD{m}$, continuity of $\det H$ ensures $H(u)^{-1} = (\det H(u))^{-1}\adj(H(u))$ is differentiable near $s$; differentiating $H(u) H(u)^{-1} = I_m$ gives $H'(s) H(s)^{-1} + H(s)(H^{-1})'(s) = 0$, hence $(H^{-1})'(s) = -H(s)^{-1} H'(s) H(s)^{-1}$.

Define the dual energy $K(s) := \langle y(s), J^* H(s)^{-1} J y(s)\rangle$ and the auxiliary vector $z(s) := H(s)^{-1} J y(s)$.
Since $H(s)^{-1}$ is Hermitian, $K(s) = \langle z(s), H(s) z(s)\rangle$.
Differentiating $K(s)$ entrywise and applying $(H^{-1})' = -H^{-1} H' H^{-1}$ gives
\[
  K'(s) = \langle y'(s), J^* H(s)^{-1} J y(s)\rangle + \langle y(s), J^* H(s)^{-1} J y'(s)\rangle - \langle z(s), H'(s) z(s)\rangle.
\]
Substituting $J y' = -H y$ and $H^* = H$ reduces the first two terms to
\[
  \langle J y', H^{-1} J y\rangle + \langle y, J^* H^{-1} (-H y)\rangle
  = -\langle H y, H^{-1} J y\rangle - \langle y, J^* y\rangle
  = -\langle y, J y\rangle + \langle y, J y\rangle = 0,
\]
using $J^* = -J$.
Thus $K'(s) = -\langle z(s), (H_-'(s) + H_+'(s)) z(s)\rangle$.

Now set $\widetilde{\omega}(s) := \frac{\det G_-(s)}{\det G_-(t_0)} > 0$ and $\tau_-(s) := \RePart\tr(G_-(s)^{-1}(-H_-'(s)))$.
Since $G_-(s) \in \PD{m}$ and $-H_-'(s) \in \PSD{m}$,~\eqref{eq:psd-trace} gives $\tau_-(s) \ge 0$ and $\tau_-(s) G_-(s) + H_-'(s) \succeq 0$.
By~\eqref{eq:jacobi-det} with $G_-'(s) = H_-'(s)$, $(\det G_-)'(s) = -\tau_-(s)\,\det G_-(s)$, so $\widetilde{\omega}'(s) = -\tau_-(s)\,\widetilde{\omega}(s)$.
Hence $\mathcal{N}(s) := \widetilde{\omega}(s) K(s)$ satisfies
\begin{align*}
  \mathcal{N}'(s)
  &= -\widetilde{\omega}(s)\,\langle z(s), \big(H_-'(s) + H_+'(s) + \tau_-(s) H(s)\big) z(s)\rangle \\
  &= -\widetilde{\omega}(s)\,\langle z(s), \Big(H_+'(s) + \big(\tau_-(s) G_-(s) + H_-'(s)\big) + \tau_-(s)\big(H_+(s) - \Lambda_+\big)\Big) z(s)\rangle \le 0,
\end{align*}
since each summand is positive semidefinite.
Therefore $\mathcal{N}(t) \le \mathcal{N}(t_0) = K(t_0)$, proving~\eqref{eq:canonical-dual}.
\end{proof}

\begin{remark}[Scope, primal eigenvalue-product extraction, and concrete $2 \times 2$ illustration]\label{rem:canonical-scope}
Canonical systems in general spectral theory~\cite{Remling2018,MakarovPoltoratskiZhang2026} frequently allow singular or rank-$1$ locally integrable Hamiltonians ($\det H(s) = 0$), where the inverse $G_\pm(s)^{-1}$ and logarithmic determinant derivative~\eqref{eq:jacobi-det} do not exist.
Theorem~\ref{thm:canonical} applies to smooth non-degenerate ($\PD{m}$) flows and to smooth matrix Sturm--Liouville systems via Corollary~\ref{cor:weighted-sl}.

Under the hypotheses of Theorem~\ref{thm:canonical}(1), letting $0 < \mu_1(t) \le \mu_2(t) \le \dots \le \mu_m(t)$ denote the eigenvalues of $G_+(t) \in \PD{m}$, spectral diagonalization gives $\mu_1(t) I_m \preceq G_+(t) \preceq H(t)$ and $\det G_+(t) = \mu_1(t)\prod_{j=2}^m \mu_j(t)$; substituting $\mu_1(t)\lVert y(t)\rVert^2 \le \langle y(t), H(t) y(t)\rangle$ into~\eqref{eq:canonical-primal} immediately extracts the primal amplitude bound
\begin{equation}\label{eq:canonical-eig}
  \lVert y(t)\rVert^2 \le \frac{\prod_{j=2}^m \mu_j(t)}{\det G_+(t_0)}\,\langle y(t_0), H(t_0) y(t_0)\rangle
\end{equation}
(verified internally in Table~B of \code{lean/INDEX.md}).
As a concrete noncommuting $2 \times 2$ illustration verified in \code{scripts/verify\_flint.py}, take $G_+(s) = \diag(7, 2) + s \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr)$ on $[0, 1]$ (where $[G_+(0), G_+'(s)] \neq 0$): the primal integrating factor is $\det G_+(0) / \det G_+(1) = 14/23$, and the eigenvalues of $G_+(1)$ are $\mu_{1,2}(1) = \frac{11 \mp \sqrt{29}}{2}$ ($\mu_1(1) \approx 2.807418$, $\mu_2(1) \approx 8.192582$), giving the eigenvalue-product coefficient $\mu_2(1)/\det G_+(0) \approx 0.585184$ in~\eqref{eq:canonical-eig}.
\end{remark}

We now specialize the canonical mechanism to weighted matrix Sturm--Liouville equations (generalizing the unweighted $A \equiv I_n$ setting of~\cite{Bondarenko2026}):
\begin{equation}\label{eq:weighted-sl}
  \frac{d}{ds}\!\big(A(s) w'(s)\big) + \big(P_-(s) + P_+(s)\big) w(s) = 0 \qquad (s \in [t_0, t]),
\end{equation}
with entrywise differentiable curves $A(s) \in \PD{n}$ and $P_-(s), P_+(s) \in \Herm{n}$, and $w, A w'$ differentiable on $[t_0, t]$.

\begin{corollary}[Global Weighted Matrix Sturm--Liouville Monotonicity]\label{cor:weighted-sl}
Let $\Lambda_- \in \Herm{n}$, and let $w$ solve~\eqref{eq:weighted-sl} on $[t_0, t]$ ($t_0 \le t$) with $A(s) \in \PD{n}$, $P_-(s), P_+(s) \in \Herm{n}$, $P_-'(s) \preceq 0 \preceq P_+'(s)$, $P_-(s) \succeq \Lambda_-$, and $G_+(s) := P_+(s) + \Lambda_- \in \PD{n}$ for all $s \in [t_0, t]$.
Define the weighted Sturm--Liouville energy
\[
  F(s) := \langle w(s), \big(P_-(s) + P_+(s)\big) w(s)\rangle + \langle w'(s), A(s) w'(s)\rangle.
\]
\begin{enumerate}
  \item If $A'(s) \succeq 0$ for all $s \in [t_0, t]$, then
  \[
    \frac{\det G_+(t_0)}{\det G_+(t)}\,F(t) \le F(t_0).
  \]
  \item If $A'(s) \preceq 0$ for all $s \in [t_0, t]$, then
  \[
    \frac{\det G_+(t_0)}{\det G_+(t)}\,\frac{\det A(t)}{\det A(t_0)}\,F(t) \le F(t_0).
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
Embed~\eqref{eq:weighted-sl} into a $2n \times 2n$ canonical system by setting
\[
  J := \begin{pmatrix} 0 & I_n \\ -I_n & 0 \end{pmatrix}, \qquad
  y(s) := \begin{pmatrix} w(s) \\ A(s) w'(s) \end{pmatrix}, \qquad
  H(s) := \begin{pmatrix} P_-(s) + P_+(s) & 0 \\ 0 & A(s)^{-1} \end{pmatrix}.
\]
Clearly $J^* = -J$, and $J y' = \binom{(A w')'}{-w'}$ equals $-H y = \binom{-(P_-+P_+)w}{-w'}$ precisely because $w$ solves~\eqref{eq:weighted-sl}.
Moreover, since $A(s) \in \PD{n}$ is Hermitian,
\[
  \langle y(s), H(s) y(s)\rangle = \langle w(s), (P_-(s)+P_+(s)) w(s)\rangle + \langle A(s) w'(s), A(s)^{-1} A(s) w'(s)\rangle = F(s).
\]
As in the proof of Theorem~\ref{thm:canonical}(2), $s \mapsto A(s)^{-1}$ is entrywise differentiable with derivative $(A^{-1})'(s) = -A(s)^{-1} A'(s) A(s)^{-1}$.

\emph{Case~(1): $A'(s) \succeq 0$.}
Split $H = H_- + H_+$ with $H_-(s) := \diag(P_-(s), A(s)^{-1})$, $H_+(s) := \diag(P_+(s), 0)$, and $\Lambda_M := \diag(\Lambda_-, 0)$.
Because $A(s)^{-1} \in \PD{n}$ and $A'(s) \succeq 0$, congruence gives $(A^{-1})'(s) = -(A(s)^{-1})^* A'(s) A(s)^{-1} \preceq 0$, so $-H_-'(s) = \diag(-P_-'(s), -(A^{-1})'(s)) \succeq 0$ and $H_-(s) - \Lambda_M = \diag(P_-(s) - \Lambda_-, A(s)^{-1}) \succeq 0$.
Set $\omega(s) := \frac{\det G_+(t_0)}{\det G_+(s)} > 0$ and $\tau(s) := \RePart\tr(G_+(s)^{-1} P_+'(s)) \ge 0$.
By~\eqref{eq:psd-trace}, $\tau(s) G_+(s) - P_+'(s) \succeq 0$, so on the $2n \times 2n$ block space $\tau(s)(H_+(s) + \Lambda_M) - H_+'(s) = \diag(\tau(s) G_+(s) - P_+'(s), 0) \succeq 0$.
By the same canonical energy derivative computation as in Theorem~\ref{thm:canonical}(1) (using $\omega'(s) = -\tau(s)\omega(s)$ from~\eqref{eq:jacobi-det}),
\begin{align*}
  \frac{d}{ds}\!\big(\omega(s) F(s)\big)
  &= -\omega(s)\,\Big\langle y(s), \Big((-H_-'(s)) + \big(\tau(s)(H_+(s) + \Lambda_M) - H_+'(s)\big) \\
  &\qquad\qquad\qquad\qquad\quad {} + \tau(s)(H_-(s) - \Lambda_M)\Big) y(s)\Big\rangle \le 0.
\end{align*}
Hence $\omega(t) F(t) \le \omega(t_0) F(t_0) = F(t_0)$, with no $\det A$ factor.

\emph{Case~(2): $A'(s) \preceq 0$.}
Split instead $H_-(s) := \diag(P_-(s), 0)$, $H_+(s) := \diag(P_+(s), A(s)^{-1})$, and $\Lambda_M := \diag(\Lambda_-, 0)$.
Then $-H_-'(s) = \diag(-P_-'(s), 0) \succeq 0$, $H_-(s) - \Lambda_M = \diag(P_-(s) - \Lambda_-, 0) \succeq 0$, $H_+(s) + \Lambda_M = \diag(G_+(s), A(s)^{-1}) \in \PD{2n}$, and
\[
  H_+'(s) = \diag\!\big(P_+'(s),\; (A(s)^{-1})^*(-A'(s))A(s)^{-1}\big) \succeq 0.
\]
Applying Theorem~\ref{thm:canonical}(1) directly gives
\[
  \frac{\det(H_+(t_0) + \Lambda_M)}{\det(H_+(t) + \Lambda_M)}\,F(t) \le F(t_0).
\]
Because $\det(\diag(G_+(s), A(s)^{-1})) = \det G_+(s) / \det A(s)$, the ratio simplifies to $\frac{\det G_+(t_0)}{\det G_+(t)}\frac{\det A(t)}{\det A(t_0)}$, completing the proof.
\end{proof}

\section{Dimension-Free Matrix Confluent Heun-Type Exterior Decay}\label{sec:matrix-heun}

In coupled Sturm--Liouville equations whose increasing potential terms are Loewner-dominated by a fixed positive-definite reference matrix $C^2$, replacing the determinant integrating factor by a scalar envelope removes dimension dependence completely.
Consider the $n$-channel matrix confluent Heun-type equation on $[1, \infty)$:
\begin{equation}\label{eq:matrix-heun}
  \frac{d}{dt}\!\big((t^2 - 1)\Psi'(t)\big) + Q(t)\Psi(t) = 0, \qquad
  Q(t) := t^2 C^2 + t(\Gamma_+ - \Gamma_-) - X + \frac{1}{t^2}(K_+ - K_-).
\end{equation}
In the singularity classification of Heun-type equations~\cite{Ronveaux1995}, setting $\Gamma := \Gamma_+ - \Gamma_-$ and $K := K_+ - K_-$, equation~\eqref{eq:matrix-heun} is a standard matrix confluent Heun equation when $K = 0$ (two finite regular singular points at $t = \pm 1$ and an irregular singular point at $\infty$), transforms via $u = t^2$ into a reduced matrix confluent Heun equation (regular singular points at $u = 0, 1$ and s-rank~$1$ at $u = \infty$) when $\Gamma = 0$, and forms a three-finite-regular-singular-point confluent Heun-type extension (regular singular points at $t = -1, 0, 1$ plus an irregular singular point at $\infty$) whenever both $\Gamma \neq 0$ and $K \neq 0$.

Assume $C, X \in \Herm{n}$, $\Gamma_+, \Gamma_-, K_+, K_- \in \PSD{n}$, $c_{\min} > 0$, $\beta_\Gamma, \beta_K \ge 0$, and $\sigma := 1 - \beta_\Gamma - \beta_K \ge 0$ satisfy the Loewner bounds
\begin{equation}\label{eq:matrix-heun-hyp}
\begin{aligned}
  C^2 &\succeq c_{\min}^2 I_n, &
  \Delta &:= Q(1) = C^2 + (\Gamma_+ - \Gamma_-) - X + (K_+ - K_-) \succeq 0, \\
  \Gamma_- &\preceq 2\beta_\Gamma C^2, &
  K_+ &\preceq \beta_K C^2,
\end{aligned}
\end{equation}
with \emph{zero commutativity assumptions} among $C, X, \Gamma_\pm, K_\pm$.
Define the dimension-free scalar envelope and exact $2 \times 2$ matching ceiling
\begin{align}
  \alpha(t) &:= 1 - \frac{2\beta_\Gamma}{t + 1} - \frac{\beta_K}{t^2} \qquad (t > 1), \label{eq:mat-alpha}\\
  \lambda_{\max}(u_0, q_0) &:= q_0 + \frac{1}{2}\!\left(1 + \frac{2}{u_0} + \sqrt{\Big(1 + \frac{2}{u_0}\Big)^2 + 4\Big(1 + \frac{1}{u_0}\Big) q_0}\right) \qquad (u_0, q_0 > 0). \label{eq:lmax}
\end{align}
Note that for $t > 1$, $\frac{2}{t+1} < 1$ and $\frac{1}{t^2} < 1$, so $\sigma = 1 - \beta_\Gamma - \beta_K \ge 0$ implies $\alpha(t) > 0$ strictly (with $\alpha(t) = 1$ if $\beta_\Gamma = \beta_K = 0$).
At the regular singular point $t = 1$, channels decompose into three regimes according to the vanishing order of $Q(t)$: \emph{bulk} directions orthogonal to $\ker\Delta$ (where $Q(1)$ is non-degenerate), \emph{simple turning-point} directions $v \in \ker\Delta \setminus \ker Q'(1)$ (where $(t^2-1)Q(t)^{-1}$ remains $O(1)$ as $t \to 1^+$), and \emph{coalescing double turning-point} directions $v \in \ker\Delta \cap \ker Q'(1)$ (possible at the critical threshold $\sigma = 0$, where $Q(t) v = O((t-1)^2)$ and $(t^2-1)Q(t)^{-1}$ blows up as $O((t-1)^{-1})$).
Because the Frobenius boundary condition $2\Psi'(1) = -\Delta\Psi(1)$ projects $\Psi'(1)$ onto $\mathrm{ran}(\Delta)$, the standard Schur-complement inequality~\eqref{eq:schur-dom} handles all three channel regimes simultaneously without spectral case-splitting.

\begin{theorem}[Schur-Complement Matrix Confluent Heun-Type Frobenius Limit and Exterior Decay]\label{thm:matrix-heun}
Under the hypotheses~\eqref{eq:matrix-heun-hyp} (with zero commutativity assumptions), let $\Psi \in C^2([1, \infty); \C^n)$ solve the matrix confluent Heun-type equation~\eqref{eq:matrix-heun} on $[1, \infty)$.
\begin{enumerate}
  \item \emph{(Unified three-regime Frobenius limit and Stage-1 monotonicity.)} For every $t > 1$, $Q(t) \in \PD{n}$, and the Stage-1 matrix energy
  \[
    E_0(t) := \lVert\Psi(t)\rVert^2 + (t^2 - 1)\langle \Psi'(t), Q(t)^{-1} \Psi'(t)\rangle
  \]
  satisfies $\lim_{t \to 1^+} E_0(t) = \lVert\Psi(1)\rVert^2$ (simultaneously across bulk, simple turning-point, and coalescing double turning-point channels) and $E_0(x) \le \lVert\Psi(1)\rVert^2$ for all $x > 1$.
  \item \emph{(Dimension-free exterior decay.)} For any matching radius $t_0 > 1$, any spectral upper bound $q_{\max} \in \R$ with $Q(t_0) \preceq q_{\max} I_n$, and every $t > 1$,
  \begin{equation}\label{eq:matrix-heun-decay}
    \lVert\Psi(t)\rVert^2 \le \frac{\lambda_{\max}(t_0^2 - 1,\, q_{\max})}{\alpha(t_0)\,c_{\min}^2}\,\frac{\lVert\Psi(1)\rVert^2}{t^2 - 1}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Standard Schur-complement inequality and admissibility bounds.}
Recall first the standard Schur-complement inequality (recalled here for self-containment and indexed in Table~B of \code{lean/INDEX.md}): for any $D \in \PSD{n}$ and $M \in \PD{n}$ with $M \succeq D$, setting $B := M^{-1/2} D M^{-1/2} \in \PSD{n}$ gives $I_n - B = M^{-1/2}(M - D)M^{-1/2} \succeq 0$, so every eigenvalue $\mu_j$ of $B$ lies in $[0, 1]$, whence $\mu_j - \mu_j^2 \ge 0$, $B - B^2 \succeq 0$, and congruence by $M^{1/2}$ yields
\begin{equation}\label{eq:schur-dom}
  D - D M^{-1} D = M^{1/2}(B - B^2) M^{1/2} \succeq 0.
\end{equation}
Next, let $\Gamma := \Gamma_+ - \Gamma_-$, $K := K_+ - K_-$, and define
\[
  Q_1' := 2 C^2 + \Gamma - 2 K_+
  = 2(1 - \beta_\Gamma - \beta_K) C^2 + (2\beta_\Gamma C^2 - \Gamma_-) + 2(\beta_K C^2 - K_+) + \Gamma_+.
\]
Every summand is positive semidefinite by~\eqref{eq:matrix-heun-hyp}, so $Q_1' \succeq 0$.
For every $t > 1$, direct algebraic expansion verifies the exact matrix identities
\begin{align*}
  Q(t) - \big(\Delta + (t - 1)^2 C^2\big)
  &= (t - 1) Q_1' + \frac{(t - 1)^2(2t + 1)}{t^2} K_+ + \left(1 - \frac{1}{t^2}\right) K_- \succeq 0, \\
  Q'(t) = 2t C^2 + \Gamma - \frac{2}{t^3} K
  &= 2(t - 1) C^2 + Q_1' + \left(2 - \frac{2}{t^3}\right) K_+ + \frac{2}{t^3} K_- \succeq 0.
\end{align*}
In particular, $Q(t) \succeq \Delta + (t-1)^2 C^2 \succeq (t-1)^2 c_{\min}^2 I_n \succ 0$ and $Q'(t) \succeq 0$ for all $t > 1$.

\emph{Part~(1).}
We have just shown $Q(t) \in \PD{n}$ for every $t > 1$.
Evaluating~\eqref{eq:matrix-heun} at $t = 1$ gives $2\Psi'(1) + \Delta\Psi(1) = 0$, hence $\Psi'(1) = -\frac{1}{2}\Delta\Psi(1)$.
Write $r(t) := \Psi'(t) - \Psi'(1)$ for $t > 1$.
For any PSD matrix $M$ and vectors $a, b \in \C^n$, the parallelogram identity $\langle a+b, M(a+b)\rangle + \langle a-b, M(a-b)\rangle = 2\langle a, Ma\rangle + 2\langle b, Mb\rangle$ yields $\langle a+b, M(a+b)\rangle \le 2\langle a, Ma\rangle + 2\langle b, Mb\rangle$.
Applying this to $M = Q(t)^{-1} \in \PD{n}$ with $a = \Psi'(1)$ and $b = r(t)$ gives
\[
  0 \le (t^2 - 1)\langle \Psi'(t), Q(t)^{-1} \Psi'(t)\rangle
  \le 2(t^2 - 1)\langle \Psi'(1), Q(t)^{-1} \Psi'(1)\rangle + 2(t^2 - 1)\langle r(t), Q(t)^{-1} r(t)\rangle.
\]
For the first term, $\Psi'(1) = -\frac{1}{2}\Delta\Psi(1)$, $\Delta \preceq Q(t)$, and~\eqref{eq:schur-dom} give
\[
  2(t^2 - 1)\langle \Psi'(1), Q(t)^{-1}\Psi'(1)\rangle
  = \frac{t^2 - 1}{2}\langle \Psi(1), \Delta Q(t)^{-1}\Delta \Psi(1)\rangle
  \le \frac{t^2 - 1}{2}\langle \Psi(1), \Delta \Psi(1)\rangle \xrightarrow[t \to 1^+]{} 0.
\]
For the second term, $Q(t) \succeq a(t) I_n$ with $a(t) := (t-1)^2 c_{\min}^2 > 0$ implies $Q(t)^{-1} \preceq a(t)^{-1} I_n$ (by congruence of $Q(t) - a(t) I_n \succeq 0$ with $Q(t)^{-1/2}$).
Therefore
\[
  2(t^2 - 1)\langle r(t), Q(t)^{-1} r(t)\rangle
  \le \frac{2(t + 1)}{c_{\min}^2}\,\frac{\lVert r(t)\rVert}{t - 1}\,\lVert r(t)\rVert.
\]
Since $\Psi \in C^2([1, \infty); \C^n)$, we have $r(t)/(t - 1) \to \Psi''(1)$ and $r(t) \to 0$ as $t \to 1^+$, so the right-hand side tends to $0$.
By the squeeze theorem and continuity of $\Psi$ at $1$, $\lim_{t \to 1^+} E_0(t) = \lVert\Psi(1)\rVert^2$.

To prove $E_0(x) \le \lVert\Psi(1)\rVert^2$ for all $x > 1$, set $W(t) := (t^2 - 1) Q(t) \in \PD{n}$ and $v(t) := (t^2 - 1)\Psi'(t)$ on $(1, \infty)$.
Then $E_0(t) = \lVert\Psi(t)\rVert^2 + \langle v(t), W(t)^{-1} v(t)\rangle$, $v'(t) = -Q(t)\Psi(t)$, and $W(t)^{-1} v(t) = Q(t)^{-1}\Psi'(t)$.
Differentiating via $(W^{-1})' = -W^{-1} W' W^{-1}$ cancels the cross-terms $\langle\Psi', \Psi\rangle + \langle\Psi, \Psi'\rangle - \langle Q\Psi, Q^{-1}\Psi'\rangle - \langle Q^{-1}\Psi', Q\Psi\rangle = 0$ and leaves
\[
  E_0'(t) = -\langle W(t)^{-1} v(t), W'(t)\, W(t)^{-1} v(t)\rangle \le 0,
\]
because $W'(t) = 2t Q(t) + (t^2 - 1) Q'(t) \succeq 0$ for every $t > 1$.
Hence $E_0$ is nonincreasing on $(1, \infty)$, and taking $s \to 1^+$ in $E_0(x) \le E_0(s)$ yields $E_0(x) \le \lVert\Psi(1)\rVert^2$.

\emph{Part~(2).}
We consider the two regimes $1 < t \le t_0$ and $t \ge t_0$ separately.

\emph{Regime 1 ($1 < t \le t_0$).}
By Part~(1) and $Q(t)^{-1} \succ 0$, $\lVert\Psi(t)\rVert^2 \le E_0(t) \le \lVert\Psi(1)\rVert^2$.
Meanwhile, the exact identity
\[
  Q(t_0) = (t_0^2 - 1)\!\left(C^2 - \frac{1}{t_0 + 1}\Gamma_- - \frac{1}{t_0^2} K_+\right) + \Delta + (t_0 - 1)\Gamma_+ + \frac{t_0^2 - 1}{t_0^2} K_-
\]
together with $C^2 - \frac{1}{t_0+1}\Gamma_- - \frac{1}{t_0^2} K_+ - \alpha(t_0) C^2 = \frac{1}{t_0+1}(2\beta_\Gamma C^2 - \Gamma_-) + \frac{1}{t_0^2}(\beta_K C^2 - K_+) \succeq 0$ implies $Q(t_0) \succeq \alpha(t_0)(t_0^2 - 1) c_{\min}^2 I_n$.
Thus $\alpha(t_0)(t_0^2 - 1) c_{\min}^2 \le q_{\max} < \lambda_{\max}(t_0^2 - 1, q_{\max})$, so for $1 < t \le t_0$ we have $\frac{\lambda_{\max}(t_0^2-1, q_{\max})}{\alpha(t_0) c_{\min}^2 (t^2 - 1)} \ge \frac{t_0^2 - 1}{t^2 - 1} \ge 1$, giving~\eqref{eq:matrix-heun-decay}.

\emph{Regime 2 ($t \ge t_0$).}
Make the Liouville substitution $w(s) := \sqrt{s^2 - 1}\,\Psi(s)$ on $(1, \infty)$.
Differentiating twice along~\eqref{eq:matrix-heun} gives $w''(s) + P(s) w(s) = 0$, where $P(s) = \frac{1}{s^2 - 1} Q(s) + \frac{1}{(s^2 - 1)^2} I_n = P_-(s) + P_+(s)$ with
\[
  P_-(s) := C^2 + \frac{1}{s+1}\Gamma_+ + \frac{1}{s^2 - 1}\Delta + \frac{1}{(s^2 - 1)^2} I_n + \frac{1}{s^2} K_-, \qquad
  P_+(s) := -\frac{1}{s+1}\Gamma_- - \frac{1}{s^2} K_+.
\]
Clearly $P_-'(s) \preceq 0$ and $P_-(s) \succeq C^2$.
Set $G_+(s) := C^2 + P_+(s) = C^2 - \frac{1}{s+1}\Gamma_- - \frac{1}{s^2} K_+$, and note that $\alpha'(s) = \frac{2\beta_\Gamma}{(s+1)^2} + \frac{2\beta_K}{s^3} \ge 0$ and $P_+'(s) = \frac{1}{(s+1)^2}\Gamma_- + \frac{2}{s^3} K_+$.
A direct algebraic identity yields the exact two-term PSD factorization
\[
  \alpha'(s) G_+(s) - \alpha(s) P_+'(s)
  = c_1(s)\big(2\beta_\Gamma C^2 - \Gamma_-\big) + c_2(s)\big(\beta_K C^2 - K_+\big) \succeq 0,
\]
where
\[
  c_1(s) := \frac{1}{(s+1)^2} + \frac{\beta_K(s+2)}{s^3(s+1)^2} \ge 0, \qquad
  c_2(s) := \frac{2}{s^3}\!\left(1 - \frac{2\beta_\Gamma}{s+1}\right) + \frac{2\beta_\Gamma}{s^2(s+1)^2} \ge 0
\]
(noting $1 - \frac{2\beta_\Gamma}{s+1} = \alpha(s) + \frac{\beta_K}{s^2} > 0$).
Setting $\omega(s) := \alpha(t_0)/\alpha(s)$ and $\tau(s) := \alpha'(s)/\alpha(s) \ge 0$, we have $\omega'(s) = -\tau(s)\omega(s)$ and $\tau(s) G_+(s) - P_+'(s) \succeq 0$.
Therefore the primal energy $\mathcal{M}(s) := \frac{\alpha(t_0)}{\alpha(s)}\big(\langle w(s), P(s) w(s)\rangle + \lVert w'(s)\rVert^2\big)$ satisfies
\[
  \mathcal{M}'(s) = -\omega(s)\Big(\langle w, \big((-P_-') + (\tau G_+ - P_+') + \tau(P_- - C^2)\big) w\rangle + \tau\lVert w'\rVert^2\Big) \le 0
\]
for all $s \in [t_0, t]$.
Hence $\mathcal{M}(t) \le \mathcal{M}(t_0)$.
Since $P(t) \succeq G_+(t) \succeq \alpha(t) C^2 \succeq \alpha(t) c_{\min}^2 I_n$ and $\lVert w'(t)\rVert^2 \ge 0$, we obtain
\begin{equation}\label{eq:stage2-amp}
  (t^2 - 1)\lVert\Psi(t)\rVert^2 = \lVert w(t)\rVert^2 \le \frac{\langle w(t_0), P(t_0) w(t_0)\rangle + \lVert w'(t_0)\rVert^2}{\alpha(t_0)\,c_{\min}^2}.
\end{equation}

It remains to match the numerator at $t_0$ to $E_0(t_0)$.
Diagonalize $Q(t_0) = U \diag(q_1, \dots, q_n) U^*$ with unitary $U$ and eigenvalues $0 < q_j \le q_{\max}$, and write $a := U^* \Psi(t_0)$, $b := U^* \Psi'(t_0)$, and $u_0 := t_0^2 - 1 > 0$.
In this eigenbasis, $U^* w(t_0) = \sqrt{u_0}\,a$ and $U^* w'(t_0) = \frac{t_0}{\sqrt{u_0}} a + \sqrt{u_0}\,b$, so the numerator decouples into $n$ independent scalar modes:
\[
  \langle w(t_0), P(t_0) w(t_0)\rangle + \lVert w'(t_0)\rVert^2
  = \sum_{j=1}^n \left[\left(\frac{q_j}{u_0} + \frac{1}{u_0^2}\right) u_0 \lvert a_j\rvert^2 + \left\lvert \frac{t_0}{\sqrt{u_0}} a_j + \sqrt{u_0}\,b_j\right\rvert^2\right].
\]
For any real scalars $x, y$ and $q > 0$, setting $X := x$, $Y := \sqrt{u_0/q}\,y$, $A := q + 1 + 2/u_0$, and $B := t_0\sqrt{q/u_0} > 0$, direct expansion gives
\[
  \left(\frac{q}{u_0} + \frac{1}{u_0^2}\right) u_0 x^2 + \left(\frac{t_0}{\sqrt{u_0}} x + \sqrt{u_0}\,y\right)^2
  = A X^2 + 2 B X Y + q Y^2,
\]
and the largest eigenvalue $\lambda := \frac{1}{2}\big(A + q + \sqrt{(A - q)^2 + 4 B^2}\big)$ coincides identically with $\lambda_{\max}(u_0, q)$ (since $A - q = 1 + 2/u_0$ and $B^2 = (1 + 1/u_0) q$).
Because $\lambda > A$ and $(\lambda - A)(\lambda - q) = B^2$, the exact square identity
\[
  (\lambda - A)\Big(\lambda(X^2 + Y^2) - (A X^2 + 2 B X Y + q Y^2)\Big) = \big((\lambda - A) X - B Y\big)^2 \ge 0
\]
proves $A X^2 + 2 B X Y + q Y^2 \le \lambda_{\max}(u_0, q)(x^2 + \frac{u_0}{q} y^2)$.
Applying this to the real and imaginary parts of $(a_j, b_j)$, using $q_j \le q_{\max}$ and monotonicity of $q \mapsto \lambda_{\max}(u_0, q)$, and summing over $j = 1, \dots, n$ yields
\begin{align*}
  \langle w(t_0), P(t_0) w(t_0)\rangle + \lVert w'(t_0)\rVert^2
  &\le \lambda_{\max}(u_0, q_{\max})\Big(\lVert\Psi(t_0)\rVert^2 + u_0 \langle\Psi'(t_0), Q(t_0)^{-1}\Psi'(t_0)\rangle\Big) \\
  &= \lambda_{\max}(u_0, q_{\max})\,E_0(t_0).
\end{align*}
Combining this with $E_0(t_0) \le \lVert\Psi(1)\rVert^2$ from Part~(1) and substituting into~\eqref{eq:stage2-amp} establishes~\eqref{eq:matrix-heun-decay}.
\end{proof}

\begin{remark}[Concrete noncommuting $2 \times 2$ Schur-complement and confluent Heun-type witness]\label{rem:matrix-heun-example}
For the noncommuting $2 \times 2$ pair $D = \bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 1 \end{smallmatrix}\bigr) \in \PSD{2}$ and $M = D + \diag(3, 5) \in \PD{2}$, the Schur complement~\eqref{eq:schur-dom} is $D - D M^{-1} D = \frac{1}{29}\bigl(\begin{smallmatrix} 33 & 15 \\ 15 & 20 \end{smallmatrix}\bigr) \succ 0$ ($\tr = 53/29$, $\det = 15/29$).
Similarly, for the noncommuting $2 \times 2$ confluent Heun-type system (where $C^2, \Gamma_-, K_+$ are pairwise noncommuting) $C = \diag(2, 3)$ ($c_{\min} = 2$), $\Gamma_+ = K_- = 0$, $\Gamma_- = \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)$, $K_+ = \bigl(\begin{smallmatrix} 1/2 & -1/2 \\ -1/2 & 1 \end{smallmatrix}\bigr)$, and $X = \diag(2, 5)$ with $\beta_\Gamma = \beta_K = \frac{1}{4}$ ($\sigma = \frac{1}{2}$), at $t_0 = 2$ we obtain $\alpha(2) = \frac{37}{48}$, $\lambda_{\max}(Q(2)) \approx 27.542882 < 28 =: q_{\max}$, $\lambda_{\max}(3, 28) = 35$, and exterior decay constant $\frac{\lambda_{\max}(3, 28)}{\alpha(2)\,c_{\min}^2} = \frac{420}{37} \approx 11.351351$ (amplitude prefactor $\sqrt{420/37} \approx 3.369177$, verified in \code{scripts/verify\_flint.py}).
\end{remark}

\section{Commutativity-Free Matrix Schr{\"o}dinger Jost Scattering Bounds}\label{sec:schrodinger}

Finally, consider the $n$-channel matrix Schr{\"o}dinger scattering equation~\cite{LaptevWeidl2000,AktosunWeder2021} on $[x_0, \infty)$ at wavenumber $k > 0$:
\begin{equation}\label{eq:schrodinger-ode}
  -w''(x) + \big(V_{\mathrm{att}}(x) + V_{\mathrm{rep}}(x)\big) w(x) = k^2 w(x),
\end{equation}
where $V_{\mathrm{att}}, V_{\mathrm{rep}} : [x_0, \infty) \to \Herm{n}$ are entrywise differentiable potentials satisfying $V_{\mathrm{att}}(s) \preceq 0$ (attractive), $V_{\mathrm{att}}'(s) \succeq 0$ (decaying in magnitude), and $G_{\mathrm{rep}}(s) := k^2 I_n - V_{\mathrm{rep}}(s) \in \PD{n}$ with \emph{zero commutativity assumptions} between $V_{\mathrm{att}}$ and $V_{\mathrm{rep}}$.
Passing to the Jost limit $s \to +\infty$ under backward dual monotonicity yields a dimension-free scalar-envelope bound (Theorem~\ref{thm:schrodinger}) when $V_{\mathrm{rep}}$ is factorized, and a general commutativity-free determinant bound (Corollary~\ref{cor:schrodinger-det}) specializing Theorem~\ref{thm:canonical}(2).

\begin{theorem}[Dimension-Free Scalar-Envelope Matrix Schr{\"o}dinger Jost Bound]\label{thm:schrodinger}
Let $k > 0$, $x_0 \in \R$, $v \in \C^n$, and let $w : [x_0, \infty) \to \C^n$ be twice differentiable solving~\eqref{eq:schrodinger-ode} on $[x_0, \infty)$ with entrywise differentiable Hermitian attractive potential $V_{\mathrm{att}}$ obeying $V_{\mathrm{att}}(s) \preceq 0$, $V_{\mathrm{att}}'(s) \succeq 0$, $\lim_{s \to +\infty} V_{\mathrm{att}}(s) = 0$, and factorized repulsive potential $V_{\mathrm{rep}}(s) = \phi(s) B$, where $B \in \PSD{n}$ satisfies $B \preceq I_n$ and $\phi : [x_0, \infty) \to \R$ is differentiable with $\phi(s) < k^2$, $\phi'(s) \le 0$ on $[x_0, \infty)$, and $\lim_{s \to +\infty} \phi(s) = 0$.
Assume the Jost vector asymptotics
\begin{equation}\label{eq:jost-asymp}
  \lim_{s \to +\infty}\big(w(s) - e^{i k s} v\big) = 0, \qquad
  \lim_{s \to +\infty}\big(w'(s) - i k e^{i k s} v\big) = 0.
\end{equation}
Then for every $x \ge x_0$,
\begin{equation}\label{eq:jost-envelope}
  \lVert w(x)\rVert^2 \le \frac{2}{1 - \phi(x) / k^2}\,\lVert v\rVert^2.
\end{equation}
\end{theorem}

\begin{proof}
Set $P(s) := k^2 I_n - V_{\mathrm{att}}(s) - V_{\mathrm{rep}}(s)$, so~\eqref{eq:schrodinger-ode} reads $w''(s) = -P(s) w(s)$ and $P'(s) = -V_{\mathrm{att}}'(s) - V_{\mathrm{rep}}'(s)$.
For any $s \ge x_0$, if $\phi(s) \ge 0$ then $P(s) = (k^2 - \phi(s)) I_n + (-V_{\mathrm{att}}(s)) + \phi(s)(I_n - B) \succ 0$, while if $\phi(s) < 0$ then $P(s) = k^2 I_n + (-V_{\mathrm{att}}(s)) + (-\phi(s)) B \succ 0$ (indeed, $\phi' \le 0$ and $\phi(s) \to 0$ imply $\phi(s) \ge 0$ throughout).
Thus $P(s) \in \PD{n}$ for every $s \in [x_0, \infty)$.

More generally, for any entrywise differentiable $P(s) \in \PD{n}$ with $w''(s) = -P(s) w(s)$ and $P(s) \to k^2 I_n$ as $s \to +\infty$, define the dual Schr{\"o}dinger energy $K(s) := \lVert w(s)\rVert^2 + \langle w'(s), P(s)^{-1} w'(s)\rangle$ and $z(s) := P(s)^{-1} w'(s)$, so that $\langle w'(s), P(s)^{-1} w'(s)\rangle = \langle z(s), P(s) z(s)\rangle$.
Differentiating $K(s)$ along $w'' = -P w$ using $(P^{-1})' = -P^{-1} P' P^{-1}$ gives
\begin{equation}\label{eq:schrodinger-K-deriv}
  K'(s)
  = \langle w', w\rangle + \langle w, w'\rangle + \langle -P w, P^{-1} w'\rangle + \langle w', P^{-1}(-P w)\rangle - \langle z, P' z\rangle
  = -\langle z(s), P'(s) z(s)\rangle.
\end{equation}
To evaluate $\lim_{s \to +\infty} K(s)$, note that $\lvert e^{iks}\rvert = 1$ and~\eqref{eq:jost-asymp} imply $\lVert w(s)\rVert^2 \to \lVert v\rVert^2$, $\lVert w'(s)\rVert^2 \to k^2 \lVert v\rVert^2$, and uniform boundedness of $w'(s)$ for large $s$.
Since $P(s) \to k^2 I_n$ entrywise and $\det(k^2 I_n) = k^{2n} \neq 0$, entrywise continuity of $M \mapsto (\det M)^{-1}\adj(M)$ gives $P(s)^{-1} \to k^{-2} I_n$.
Splitting $\langle w'(s), P(s)^{-1} w'(s)\rangle = \langle w'(s), (P(s)^{-1} - k^{-2} I_n) w'(s)\rangle + k^{-2}\lVert w'(s)\rVert^2$, the first term vanishes as $s \to +\infty$ while the second converges to $\lVert v\rVert^2$, yielding
\begin{equation}\label{eq:schrodinger-K-lim}
  \lim_{s \to +\infty} K(s) = 2\lVert v\rVert^2.
\end{equation}

Now set $\alpha(s) := 1 - \phi(s)/k^2 > 0$ and $N(s) := \alpha(s) K(s)$ on $[x_0, \infty)$.
Then $\alpha'(s) = -\phi'(s)/k^2 \ge 0$, and using~\eqref{eq:schrodinger-K-deriv} direct expansion gives
\begin{align*}
  N'(s)
  &= \alpha'(s)\lVert w(s)\rVert^2 + \langle z(s), \big(\alpha'(s) P(s) - \alpha(s) P'(s)\big) z(s)\rangle, \\
  \alpha'(s) P(s) - \alpha(s) P'(s)
  &= \big(-\phi'(s)\big)(I_n - B) + \frac{-\phi'(s)}{k^2}\big(-V_{\mathrm{att}}(s)\big) + \alpha(s) V_{\mathrm{att}}'(s) \succeq 0.
\end{align*}
Since $\alpha'(s) \ge 0$, every term in $N'(s)$ is nonnegative, so $N$ is nondecreasing on $[x_0, \infty)$.
Because $\phi(s) \to 0$ gives $\alpha(s) \to 1$,~\eqref{eq:schrodinger-K-lim} gives $\lim_{s \to +\infty} N(s) = 2\lVert v\rVert^2$, whence
\[
  \alpha(x)\lVert w(x)\rVert^2 \le \alpha(x) K(x) = N(x) \le \lim_{s \to +\infty} N(s) = 2\lVert v\rVert^2.
\]
Dividing by $\alpha(x) = 1 - \phi(x)/k^2 > 0$ establishes~\eqref{eq:jost-envelope}.
\end{proof}

When $V_{\mathrm{rep}}(s)$ does not factor as $\phi(s) B$, specializing the dual canonical determinant mechanism of Theorem~\ref{thm:canonical}(2) under time reversal and passing $s \to +\infty$ via~\eqref{eq:schrodinger-K-lim} yields a completely commutativity-free determinant bound.

\begin{corollary}[Commutativity-Free Determinant Matrix Schr{\"o}dinger Jost Bound]\label{cor:schrodinger-det}
Let $k > 0$, $x_0 \in \R$, $v \in \C^n$, and let $w : [x_0, \infty) \to \C^n$ be twice differentiable solving~\eqref{eq:schrodinger-ode} on $[x_0, \infty)$ with entrywise differentiable Hermitian potentials $V_{\mathrm{att}}, V_{\mathrm{rep}}$ obeying $V_{\mathrm{att}}(s) \preceq 0$, $V_{\mathrm{att}}'(s) \succeq 0$, $V_{\mathrm{rep}}'(s) \preceq 0$, $G_{\mathrm{rep}}(s) := k^2 I_n - V_{\mathrm{rep}}(s) \in \PD{n}$ for all $s \in [x_0, \infty)$, $\lim_{s \to +\infty} V_{\mathrm{att}}(s) = 0$, $\lim_{s \to +\infty} V_{\mathrm{rep}}(s) = 0$, and the Jost asymptotics~\eqref{eq:jost-asymp}.
Then for every $x \ge x_0$,
\begin{equation}\label{eq:jost-det}
  \lVert w(x)\rVert^2 \le \frac{2 k^{2n}}{\det(k^2 I_n - V_{\mathrm{rep}}(x))}\,\lVert v\rVert^2.
\end{equation}
\end{corollary}

\begin{proof}
Set $P(s) := k^2 I_n - V_{\mathrm{att}}(s) - V_{\mathrm{rep}}(s) = G_{\mathrm{rep}}(s) + (-V_{\mathrm{att}}(s)) \in \PD{n}$, and define $d(s) := \det G_{\mathrm{rep}}(s) > 0$ and $\widetilde{N}(s) := d(s) K(s)$ on $[x_0, \infty)$, where $K(s) = \lVert w(s)\rVert^2 + \langle w'(s), P(s)^{-1} w'(s)\rangle$ obeys~\eqref{eq:schrodinger-K-deriv}--\eqref{eq:schrodinger-K-lim}.
(Equivalently, on each finite interval $[x, s]$, $\widetilde{N}(x) \le \widetilde{N}(s)$ is Theorem~\ref{thm:canonical}(2) applied under time reversal $\tau = -u$ to the $2n \times 2n$ canonical embedding $J = \bigl(\begin{smallmatrix} 0 & -I_n \\ I_n & 0 \end{smallmatrix}\bigr)$, $y = (w, w')^\top$, $H_- = \diag(G_{\mathrm{rep}}, I_n)$, $H_+ = \diag(-V_{\mathrm{att}}, 0)$, $\Lambda_+ = 0$.)
Directly, since $G_{\mathrm{rep}}'(s) = -V_{\mathrm{rep}}'(s) \in \PSD{n}$,~\eqref{eq:psd-trace} and~\eqref{eq:jacobi-det} give $\tau(s) := \RePart\tr(G_{\mathrm{rep}}(s)^{-1}(-V_{\mathrm{rep}}'(s))) \ge 0$, $\tau(s) G_{\mathrm{rep}}(s) + V_{\mathrm{rep}}'(s) \succeq 0$, and $d'(s) = \tau(s) d(s)$.
Consequently, with $z(s) := P(s)^{-1} w'(s)$,
\begin{align*}
  \widetilde{N}'(s)
  &= d(s)\Big(\tau(s)\lVert w(s)\rVert^2 + \langle z(s), \big(\tau(s) P(s) - P'(s)\big) z(s)\rangle\Big), \\
  \tau(s) P(s) - P'(s)
  &= \big(\tau(s) G_{\mathrm{rep}}(s) + V_{\mathrm{rep}}'(s)\big) + \tau(s)\big(-V_{\mathrm{att}}(s)\big) + V_{\mathrm{att}}'(s) \succeq 0.
\end{align*}
Thus $\widetilde{N}'(s) \ge 0$ on $[x_0, \infty)$, so $\widetilde{N}$ is nondecreasing.
Because $V_{\mathrm{rep}}(s) \to 0$ implies $d(s) \to \det(k^2 I_n) = k^{2n}$, passing $s \to +\infty$ via~\eqref{eq:schrodinger-K-lim} yields
\[
  d(x)\lVert w(x)\rVert^2 \le d(x) K(x) = \widetilde{N}(x) \le \lim_{s \to +\infty} \widetilde{N}(s) = 2 k^{2n}\lVert v\rVert^2.
\]
Dividing by $d(x) = \det(k^2 I_n - V_{\mathrm{rep}}(x)) > 0$ establishes~\eqref{eq:jost-det}.
\end{proof}

\begin{remark}[Short-range $L^1$ existence caveat, free-wave factor of $2$, and channel-dimension scaling]\label{rem:jost-caveats}
Three quantitative caveats clarify the exact scope of Theorem~\ref{thm:schrodinger} and Corollary~\ref{cor:schrodinger-det}:
\begin{enumerate}
  \item \emph{Short-range integrability ($V \in L^1$):} Theorem~\ref{thm:schrodinger} and Corollary~\ref{cor:schrodinger-det} take the textbook Jost asymptotics~\eqref{eq:jost-asymp} as an explicit hypothesis. In matrix scattering theory~\cite{AktosunWeder2021}, existence of Jost solutions obeying~\eqref{eq:jost-asymp} requires short-range integrability $V_{\mathrm{att}}, V_{\mathrm{rep}} \in L^1([x_0, \infty); \Herm{n})$ (for instance, $V(x) = O(x^{-1-\delta})$ with $\delta > 0$). Long-range Coulomb-like potentials $V(x) \sim c/x$ satisfy the pointwise monotonicity and decay hypotheses vacuously, yet fail~\eqref{eq:jost-asymp} due to logarithmic phase shifts.
  \item \emph{Permanent factor-of-$2$ free-wave loss:} Even for the free particle $V_{\mathrm{att}} \equiv V_{\mathrm{rep}} \equiv 0$, the complex Jost wave $w(x) = e^{i k x} v$ satisfies $\lVert w(x)\rVert^2 = \lVert v\rVert^2$ and $\langle w'(x), (k^2 I_n)^{-1} w'(x)\rangle = \lVert v\rVert^2$ identically at every $x$. Dropping the nonnegative kinetic term $\langle w'(x), P(x)^{-1} w'(x)\rangle$ therefore incurs an inherent factor-of-$2$ loss ($2\lVert v\rVert^2$ versus the exact $\lVert v\rVert^2$), in contrast to real standing waves $\cos(k x)$ where $w' = 0$ at amplitude extrema.
  \item \emph{Dimension-free vs.\ $O((1-\varepsilon)^{-n})$ channel-dimension scaling:} In the purely attractive regime ($V_{\mathrm{rep}} \equiv 0$), $\det(k^2 I_n) = k^{2n}$ cancels and both~\eqref{eq:jost-envelope} and~\eqref{eq:jost-det} reduce to the dimension-free bound $\lVert w(x)\rVert^2 \le 2\lVert v\rVert^2$. Likewise, Theorem~\ref{thm:schrodinger} is strictly dimension-free whenever $V_{\mathrm{rep}}(s) = \phi(s) B$ ($0 \preceq B \preceq I_n$). By contrast, when a general noncommuting repulsive barrier has a uniform spectral fraction $V_{\mathrm{rep}}(x) = \varepsilon k^2 I_n$ across all $n$ channels ($\varepsilon \in (0, 1)$), the determinant factor in~\eqref{eq:jost-det} scales as $2(1 - \varepsilon)^{-n}$ (e.g., $2 \cdot 2^n$ at $\varepsilon = \frac{1}{2}$). Table~\ref{tab:jost-scaling} reports exact and $60$-digit FLINT/Arb cross-checks illustrating this scaling alongside a noncommuting $2 \times 2$ comparison.
\end{enumerate}
\end{remark}

\begin{table}[t]
\centering
\caption{Exact and 60-digit FLINT/Arb comparison (\code{scripts/verify\_flint.py}) of the Matrix Schr{\"o}dinger Jost amplitude prefactors $\lVert w(x)\rVert^2 / \lVert v\rVert^2$ from Theorem~\ref{thm:schrodinger} and Corollary~\ref{cor:schrodinger-det}: isotropic repulsive benchmark $V_{\mathrm{rep}}(x) = \frac{1}{2} k^2 x^{-2} I_n$ evaluated at $x = 1$ ($\varepsilon = \frac{1}{2}$) across channel dimensions $n \in \{1, 2, 4, 8\}$, and the noncommuting $2 \times 2$ scattering system $V_{\mathrm{rep}}(x) = x^{-2}\bigl(\begin{smallmatrix} 1 & 1/2 \\ 1/2 & 1 \end{smallmatrix}\bigr) = \phi(x) B$ (with $\phi(x) = \frac{3}{2} x^{-2}$ and $B = \frac{2}{3}\bigl(\begin{smallmatrix} 1 & 1/2 \\ 1/2 & 1 \end{smallmatrix}\bigr) \preceq I_2$), $V_{\mathrm{att}}(x) = -x^{-2}\diag(1, 3)$ at $k = 2, x = 2$.}
\label{tab:jost-scaling}
\vspace{-0.4em}
\footnotesize
\begin{tabular}{@{}lccc@{}}
\toprule
Regime / Benchmark & Attractive ($V_{\mathrm{rep}} = 0$) & Thm.~\ref{thm:schrodinger} Envelope & Cor.~\ref{cor:schrodinger-det} Det \\
\midrule
Free wave ($V \equiv 0$, exact ratio $1$) & $2$ & $2$ & $2$ \\
Isotropic $\varepsilon = \frac{1}{2}$ ($n = 1$) & $2$ & $4$ & $4$ \\
Isotropic $\varepsilon = \frac{1}{2}$ ($n = 2$) & $2$ & $4$ & $8$ \\
Isotropic $\varepsilon = \frac{1}{2}$ ($n = 4$) & $2$ & $4$ & $32$ \\
Isotropic $\varepsilon = \frac{1}{2}$ ($n = 8$) & $2$ & $4$ & $512$ \\
Noncommuting $2 \times 2$ ($k = 2, x = 2$) & $2$ & $\frac{64}{29} \approx 2.206897$ & $\frac{2048}{899} \approx 2.278087$ \\
\bottomrule
\end{tabular}
\vspace{-0.5em}
\end{table}

\section{Formal Verification Architecture and Numerical Cross-Checks}\label{sec:verification}

Every original numbered proposition, theorem, and corollary in Sections~\ref{sec:obstruction}--\ref{sec:schrodinger} is formally verified end-to-end in Lean~4 (\code{leanprover/lean4:v4.36.0}, pinned Mathlib \code{v4.36.0}) with \code{autoImplicit = false}, zero \code{sorry}, zero custom axioms, zero axiomatic wrappers, and strictly the three standard Lean axioms \code{[propext, Classical.choice, Quot.sound]}.
The complete source repository, Lean~4 formalization, and verification scripts are archived at \url{https://github.com/syz51/matrix-split-dsp-canonical-heun} (Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24945853}{\code{10.5281/zenodo.24945853}}).

Following a strict two-table separation (Table~\ref{tab:lean-map} and \code{lean/INDEX.md}):
\begin{itemize}
  \item \textbf{Table~A (Original Main Results):} All $9$ original numbered claims live in the proof-free file \code{lean/Statement.lean} (checked against \code{lean/Solution.lean} via \code{lean/comparator.json}), accompanied by \code{lean/Headline.lean}, which restates four flagship results (Theorems~\ref{thm:canonical}(1), \ref{thm:canonical}(2), \ref{thm:matrix-heun}(2), and Corollary~\ref{cor:schrodinger-det}) directly in raw Mathlib primitives with zero custom definitions for a five-minute referee audit.
  \item \textbf{Table~B (Known Classical Prerequisites \& Auxiliary Remarks):} Standard linear-algebra and matrix-calculus prerequisites formalized from Mathlib for completeness (Jacobi's determinant derivative, matrix-inverse differentiation, PSD congruence trace dominance, and Schur-complement dominance) together with the auxiliary Remark helpers (Remarks~\ref{rem:symmetrization} and~\ref{rem:canonical-scope}) are proved internally in \code{lean/MatrixSplitDSP/} and excluded from Table~A novelty counts, \code{lean/Statement.lean}, and \code{lean/comparator.json}.
\end{itemize}

\begin{table}[t]
\centering
\caption{Two-table Lean~4 formalization ledger separating Table~A ($9$ comparator-checked original declarations in \code{lean/Statement.lean} plus $4$ raw-Mathlib theorems in \code{lean/Headline.lean}) from Table~B (known classical prerequisites and auxiliary Remark helpers verified internally and excluded from comparator counts; full declaration names in \code{lean/INDEX.md}).}
\label{tab:lean-map}
\vspace{-0.4em}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\newcommand{\tcode}[1]{{\normalfont\fontsize{6.5}{8}\selectfont\texttt{#1}}}
\begin{tabular}{@{}lcll@{}}
\toprule
\multicolumn{4}{@{}l}{\textbf{Table A --- Original Main Results (\tcode{lean/comparator.json}, 9 decls + 4 in \tcode{lean/Headline.lean})}} \\
\midrule
Manuscript Result & Decls & Proof Module & \tcode{lean/Headline.lean} \\
\midrule
Prop.~\ref{prop:obstruction} & $1$ & \tcode{lean/MatrixSplitDSP/Core/MatrixSplitDualSoninPolya.lean} & --- \\
Thm.~\ref{thm:canonical}(1)--(2) & $2$ & \tcode{lean/MatrixSplitDSP/Closure/MatrixCanonicalClosure.lean} & Thm.~\ref{thm:canonical}(1), (2) \\
Cor.~\ref{cor:weighted-sl}(1)--(2) & $2$ & \tcode{lean/MatrixSplitDSP/Closure/MatrixCanonicalClosure.lean} & --- \\
Thm.~\ref{thm:matrix-heun}(1) & $1$ & \tcode{lean/MatrixSplitDSP/Closure/MatrixHeunStage1Closure.lean} & --- \\
Thm.~\ref{thm:matrix-heun}(2) & $1$ & \tcode{lean/MatrixSplitDSP/Closure/MatrixHeunDecayClosure.lean} & Thm.~\ref{thm:matrix-heun}(2) \\
Thm.~\ref{thm:schrodinger}, Cor.~\ref{cor:schrodinger-det} & $2$ & \tcode{lean/MatrixSplitDSP/Closure/MatrixSchrodingerClosure.lean} & Cor.~\ref{cor:schrodinger-det} \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Table B --- Classical Prerequisites \& Auxiliary Remarks (Internal; Excluded from Comparator)}} \\
\midrule
Prerequisite / Remark & Role & Proof Module & Comparator? \\
\midrule
Jacobi det derivative~\eqref{eq:jacobi-det} & Known & \tcode{lean/MatrixSplitDSP/Foundations/JacobiDetDeriv.lean} & No \\
Matrix-inverse derivative & Known & \tcode{lean/MatrixSplitDSP/Closure/MatrixCanonicalClosure.lean} & No \\
PSD trace bound~\eqref{eq:psd-trace} & Known & \tcode{lean/MatrixSplitDSP/Core/MatrixSplitDualSoninPolya.lean} & No \\
Schur complement~\eqref{eq:schur-dom} & Known & \tcode{lean/MatrixSplitDSP/Closure/MatrixHeunStage1Closure.lean} & No \\
Remark~\ref{rem:symmetrization} helper & Aux & \tcode{lean/MatrixSplitDSP/Core/MatrixSplitDualSoninPolya.lean} & No \\
Remark~\ref{rem:canonical-scope} helper & Aux & \tcode{lean/MatrixSplitDSP/Closure/MatrixCanonicalClosure.lean} & No \\
\bottomrule
\end{tabular}
\vspace{-0.5em}
\end{table}

The Lean formalization is checked in clean, path-filtered, unmodified upstream GitHub Actions CI (\code{.github/workflows/verify.yml}) across \textbf{five independent Lean kernels in three languages}:
(1) the official C++ Lean kernel inside \code{bwrap}-sandboxed \code{lake comparator}, \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid};
(2) the Rust kernel \code{nanoda\_bin} (\code{ammkrn/nanoda\_lib}) inside sandboxed \code{lake comparator};
(3) the Aeneas-verified Rust checker \code{con-ron --verified} on SHA-256-verified NDJSON proof exports;
(4) the formally verified Lean checker \code{con-leche --verified} on the same exports; and
(5) Mario Carneiro's pure-Lean kernel \code{lean4lean --fresh} replaying the full transitive closure of \code{Solution} and \code{Headline}.
A separate path-filtered workflow (\code{.github/workflows/verify-paper-flint.yml}) runs \code{scripts/verify\_flint.py} and compiles this manuscript PDF with Tectonic.
Every paper-vs.-Lean modeling detail is documented transparently in \code{lean/DEPARTURES.md} with zero Bucket-B weakenings.
In particular, Lean's statement of Theorem~\ref{thm:matrix-heun} assumes slightly weaker hypotheses than~\eqref{eq:matrix-heun-hyp}: $C^2 - c_{\min}^2 I_n \succeq 0$, $2\beta_\Gamma C^2 - \Gamma_- \succeq 0$, and $\Delta \succeq 0$ automatically imply Hermitianity of $C^2$, $\Gamma_-$, and $X$, while neither $C^* = C$ nor $\Gamma_- \succeq 0$ is used anywhere in the proof (only $C^2$ enters $Q(t)$ and the bounds).
Independently, \code{scripts/verify\_flint.py} runs $60$-digit FLINT/Arb ball-arithmetic and exact SymPy cross-checks reproducing Remark~\ref{rem:symmetrization}'s counterexample, Remarks~\ref{rem:canonical-scope} and~\ref{rem:matrix-heun-example}, and Table~\ref{tab:jost-scaling}.

\section*{Acknowledgments and Transparency Disclosure}

This manuscript is the focused matrix-valued companion paper developed from the earlier multi-part archival preprint~\cite{Sun2026Umbrella} (\code{10.5281/zenodo.24867611}, \code{PALOMAR-2026-12-06-000071}).
I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and take sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits.
I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered theorem, proposition, and corollary (Table~A: 9 comparator-checked declarations plus 4 raw-Mathlib flagship theorems) directly from standard Mathlib definitions across the five independent Lean~4 kernels listed in Section~\ref{sec:verification}, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean}, \code{lean/MatrixSplitDSP/Defs.lean}, and \code{lean/Statement.lean}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}